\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[hmargin=1.15in,vmargin=1.06in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,mathtools,microtype,array,enumitem,etoolbox}
\usepackage[hidelinks,breaklinks=true,pdfauthor={Adam Henriksson},
  pdftitle={A characterization of Babai invariant groups},
  pdfsubject={Character sums on isomorphic Cayley graphs}]{hyperref}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\allowdisplaybreaks[1]
\newcommand{\F}{\mathbb F}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\E}{\mathcal E}
\newcommand{\LD}{\mathcal D}
\newcommand{\FF}{\mathcal F}
\newcommand{\KK}{\mathcal K}

\title{A characterization of Babai invariant groups}
\author[]{Adam Henriksson}

\date{15 December 2026.\quad\textit{Revised}: 18 December 2026}

\begin{document}
\begin{abstract}
A finite group $G$ is Babai invariant if isomorphic undirected Cayley
graphs on $G$ have the same sets of character sums in each degree.
Abdollahi and Zallaghi asked which finite groups have this property.
We show that every Babai invariant group is solvable. In the
nilpotent case we obtain precisely the abelian groups and the
groups $Q_8\times A$ with $A$ abelian of odd order. We also give
a classification for semidirect products $P\rtimes H$, where
$P$ is an abelian $p$-group and $H$ is an abelian $p'$-group
acting faithfully on $P$. For an arbitrary finite group,
Theorem~\ref{th:factor} gives a necessary and sufficient condition
in terms of two exact factorizations with a common factor.
We present a computer-assisted proof, verified in Lean~4. The results have not been independently reviewed.
\end{abstract}
\maketitle

\section{Introduction}
In his paper on the spectra of Cayley graphs, Babai
\cite[Problem~3.3]{Babai} asked whether certain sets of character
sums are determined by the isomorphism type of a Cayley digraph.
Abdollahi and Zallaghi \cite{AZ1} gave counterexamples even for
undirected graphs. They asked which finite groups satisfy the
condition for all their undirected Cayley graphs
\cite[Question~3.9]{AZ1}, \cite[Question~1.7]{AZ2}.

Let $G$ be a finite group and write $G^\#=G\setminus\{1\}$.
For an inverse-closed $S\subseteq G^\#$ the undirected Cayley graph
$\operatorname{Cay}(G,S)$ has edges $\{g,gs\}$ for $g\in G$ and
$s\in S$. The set $S$ need not generate $G$. For each positive
integer $d$ define
\[
 M_d(S)=\left\{ \sum_{s\in S}\chi(s):\
          \chi\in\Irr(G),\ \chi(1)=d\right\},
\]
where $\Irr(G)$ denotes the set of irreducible complex characters
of $G$. Repeated values are counted once. We call $G$
\emph{Babai invariant}, or a BI-group \cite[Definition~1.3]{AZ2},
if for all such $S,T$,
\[
 \operatorname{Cay}(G,S)\simeq\operatorname{Cay}(G,T)
 \quad\Longrightarrow\quad M_d(S)=M_d(T)\quad\text{for all } d .
\]

For abelian $G$, the only set to consider is $M_1(S)$, the set
of eigenvalues of the graph. In general, if $\rho$ affords $\chi$
of degree $d$, the sum for $\chi$ is the trace of
$\sum_{s\in S}\rho(s)$. This matrix occurs $d$ times in the regular
representation \cite[Theorem~3.1]{Babai}. The spectrum gives the
eigenvalues with their multiplicities. For $d>1$ one still has to
determine which $d$ of them to add.

A group $G$ is a CI-group if, whenever the two graphs are isomorphic,
some automorphism of $G$ takes $S$ to $T$. Such an automorphism
permutes the irreducible characters of each degree. Thus every
CI-group is a BI-group. Both this and the abelian case are due to
Abdollahi and Zallaghi \cite{AZ1} (see also \cite[Theorem~2.2]{AZ2}).
Their examples of orders $20$ and $42$ \cite[Theorems~1.5 and~1.6]{AZ2}
show that a nonabelian BI-group need not be a CI-group.

We construct the BI-groups by extensions. Write $O_p(G)$ for
the largest normal $p$-subgroup of $G$. The Lean proof covers
the criterion in Theorem~\ref{th:main}(a).

\begin{theorem}\label{th:main}
Start with the trivial group. From a group $H$ already retained,
form extensions $G$ by the following rules.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Take an extension with kernel $C_p$ for a prime $p$. Equivalently,
take an action of $H$ on $C_p$ and any normalized $2$-cocycle for
that action.
\item Take $V\rtimes H$, with $V=\F_p^a$, $a\ge2$,
$p\nmid |H|$, and a linear action for which
$\langle H,-I\rangle$ is transitive on $V\setminus\{0\}$.
\end{enumerate}
Discard a candidate if subgroups of the same order differ in
normality or if any nontrivial $O_p(G)$ violates
Proposition~\ref{prop:fitting}. Retain a remaining candidate precisely
when it satisfies either of the following equivalent conditions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The coefficient identities of Theorem~\ref{th:factor} hold
for all simultaneous exact factorizations specified there.
\item The scalar $\LD(G)$ of \eqref{eq:test} vanishes.
\end{enumerate}
Up to isomorphism the groups obtained are exactly the BI-groups.
In particular every BI-group is solvable.
\end{theorem}

To obtain the groups of order $n$ it suffices to keep one
representative of each isomorphism type at orders dividing $n$.
The solvability assertion uses the classification of finite simple
groups in the proof of Theorem~\ref{th:solvable}. The restrictions
on normal subgroups alone do not suffice. For instance, $Q_8\times C_3$
and the nontrivial semidirect product $Q_8\rtimes C_3$ both satisfy
them, but only the direct product is BI (Section~\ref{sec:nil}).

The two tests come from different ways of comparing Cayley graphs.
In Section~\ref{sec:test} we count isomorphisms, giving each pair
of graphs a weight which detects a missing character sum.
In Section~\ref{sec:factor} we start with two regular actions on
one vertex set and consider all graphs admitting both actions at
once. Both tests are finite and use only the multiplication table.
In Section~\ref{sec:words} we express condition~(b) of
Theorem~\ref{th:main} by counting solutions of group equations
depending only on the order. Section~\ref{sec:split} gives a version
using arithmetic modulo primes.

For several families we can dispense with both tests.
Theorem~\ref{th:nil} deals with nilpotent groups. The following
result deals with semidirect products of two abelian groups of
coprime orders when the kernel is a $p$-group and the action is
faithful.

\begin{theorem}\label{th:abelian}
Let $P$ be a nontrivial abelian $p$-group and let a finite abelian
$p'$-group $H$ act faithfully on $P$. Then $P\rtimes H$ is BI if
and only if either
\begin{enumerate}[label=\textup{(\alph*)}]
\item each element of $H$ acts by multiplication by a unit modulo
the exponent of $P$, in additive notation, or
\item $P$ is elementary abelian and $\langle H,-I\rangle$ is
transitive on the nonzero vectors.
\end{enumerate}
\end{theorem}

In particular, $C_p\rtimes C_m$ is BI for every faithful action
with $m\mid p-1$. The two examples of orders $20$ and $42$ above
are obtained by taking $m=p-1$ for $p=5$ and $7$. On $\F_5^2$ the
action of $C_2$ by $-I$ gives a BI-group, whereas the action by
$\operatorname{diag}(1,-1)$ does not. We say that an action as in
(b) is \emph{transitive up to sign}. Thus any nonzero vector can
be taken to any other or to its negative.

For the standard results on characters and on finite groups we
refer to Isaacs \cite{Isaacs,Group}.

\section{Subgroups and quotients}
For $\chi\in\Irr(G)$, let $V_\chi$ afford $\chi$. Write
$f_\chi(K)=\dim(V_\chi^K)/\chi(1)$ for the fraction of the
dimension fixed by $K\le G$. We shall compare these fractions
using unions of complete graphs.

\begin{lemma}\label{lem:basic}
In a BI-group, two subgroups of the same order have identical
sets of fixed fractions $f_\chi$ in each degree. If one subgroup
is normal so is the other. More generally, an isomorphism of any
two subgroups preserves the ambient sets of character sums on
every inverse-closed subset of the first subgroup disjoint
from the identity. Every quotient
of a BI-group is BI.
\end{lemma}
\begin{proof}
If $S\subseteq K^\#$, each left coset of $K$ carries a copy of
$\operatorname{Cay}(K,S)$, and there are no edges between cosets. An isomorphism
of subgroups carrying one set to the other therefore gives an
isomorphism of the two ambient graphs. In particular, taking $S=K^\#$ gives
$[G:K]$ disjoint complete graphs of order $|K|$. Averaging over $K$ gives
$\sum_{k\in K^\#}\chi(k)=\chi(1)(|K|f_\chi(K)-1)$.
A normal subgroup gives only fractions $0,1$. Conversely, if only
these occur, its averaging idempotent acts as zero or the identity
on each irreducible,
so it is central in the complex group algebra. Its support is
then stable under conjugation, proving normality.

For the quotient $Q=G/N$, lift the connection sets to their full
preimages. This replaces each vertex by an independent set of
size $|N|$ and preserves isomorphism. Inflated irreducibles give
$|N|$ times the original sums, and all other irreducibles give
zero by averaging over $N$. A discrepancy at a nonzero value
therefore survives. Suppose the only discrepancy in some degree $d$
is at zero. Pass to complements in $Q^\#$. A character giving the missing value must be
nonprincipal, since isomorphic graphs have the same valency and
the empty sets agree. A nonprincipal sum $z$ becomes $-d-z$,
so there is now a discrepancy at $-d$. A principal character cannot
supply this negative value.
\end{proof}

In degree one, Lemma~\ref{lem:basic} gives a strengthening of
a result of Abdollahi and Zallaghi \cite[Theorem~5.1]{AZ2}. Suppose $h$ and $k$
have the same order, $h\notin G'$ and $k\in G'$. Every linear
character is trivial on $\langle k\rangle$, whereas some linear
character is nontrivial on $\langle h\rangle$, since the intersection
of their kernels is $G'$. Thus $\langle k\rangle$ gives only the
fixed fraction $1$, and $\langle h\rangle$ gives both $0$ and $1$.
Hence $G$ cannot be BI. Comparing the cyclic subgroups dispenses
with the assumption that all linear characters take real values
at $h$.

\section{Abelian normal subgroups}\label{sec:modules}
We first prove a restriction which does not require the extension
to split. Let $V=\F_p^a$ be a normal elementary abelian subgroup
of a BI-group $G$, with $a\ge2$. Let $H$ denote the conjugation
image on $V$. If $H$ preserves a proper nonzero subspace of
dimension $j$, Lemma~\ref{lem:basic} forces every $j$-space to be
invariant. Taking intersections shows that every line is invariant,
so the action is scalar.

\begin{proposition}\label{prop:trans}
If the action on $V$ is irreducible then $\langle H,-I\rangle$ is
transitive on $V\setminus\{0\}$. In this case $V$ is Sylow in $G$.
\end{proposition}
\begin{proof}
Suppose first that $V$ is not a Sylow $p$-subgroup. Choose a
Sylow $p$-subgroup $P$ containing $V$ and take $U/V$ of order $p$
in $P/V$.
Since $V$ is noncyclic, $U$ has a maximal subgroup $W\ne V$.
It has the order of $V$ and is normal in $G$ by
Lemma~\ref{lem:basic}. But $W\cap V$ has dimension $a-1$,
contradicting irreducibility.

Identify the characters of $V$ with its dual $V^*$ using a fixed
primitive $p$-th root $\zeta$. By Clifford's theorem \cite{Isaacs}, the
constituents of $\chi|_V$ form one $H$-orbit and occur with the
same multiplicity. Thus $\chi|_V/\chi(1)$ is the average of the
linear characters in this orbit in $V^*$. Every orbit occurs, by
induction of a linear character. For inverse-closed sums we may
equally average over $L=\langle H,-I\rangle$.

Consider the $L$-orbits on the projective space of $V^*$.
For a projective point $u$, let $K_u$ be the kernel of any
nonzero linear form representing $u$. If an orbit of nonzero
forms projects onto an orbit $B$ of points, it contains the same
number of forms over each point of $B$, by transitivity. The only fixed fraction strictly between $0$ and $1$
for $K_u$ is $1/|B|$, where $u\in B$. Indeed a nonzero dual vector
is trivial on $K_u$ exactly when its direction is $u$, and there
are no invariant dual lines. Lemma~\ref{lem:basic} implies that all
the $B$ have the same size $t>1$.

Choose distinct dual points $u,v$ and let $D$ be their projective
line. Consider the sum on $K_u\cup K_v$, including zero by adding
one to the normalized sum. On a nonzero orbit over $B$, its value,
multiplied by $t/p^{a-2}$, is
\begin{equation}\label{eq:union}
 p\big({\bf1}_{u\in B}+{\bf1}_{v\in B}\big)-|B\cap D|.
\end{equation}
This follows by subtracting the sum on $K_u\cap K_v$. The zero
orbit instead gives $t(2p-1)$. The sets of these values agree
for every pair $u,v$ by the subgroup isomorphism assertion of
Lemma~\ref{lem:basic}, since $\mathrm{GL}(V)$ is transitive on
ordered pairs of distinct dual directions. Here we may take the
union over all degrees after normalizing.

Suppose there is more than one projective orbit. Pairs from different
orbits give at most $p-1$ in \eqref{eq:union}. A pair from the same
orbit gives at least $p-1$ on that orbit, with strict inequality
unless the entire line belongs to it. The zero-orbit value is
larger than every value in \eqref{eq:union}. Thus every line
through two points of one orbit lies in that orbit. A line through
points of different orbits now meets each orbit in at most one point.
Choose a third point on this line. Its orbit gives $-1$ in
\eqref{eq:union}, whereas on a line contained in one orbit the
only possible values are $0$ and $p-1$.
This proves projective transitivity.

The actions on nonzero vectors and covectors have equal orbit
counts by the fixed-point formula, since the fixed-space dimensions
of a matrix and its inverse transpose agree. The same holds after
adjoining all nonzero scalars. Thus the action is projectively
transitive also on $V$. Let $k$ be the common number of nonzero
$L$-orbits before adjoining these scalars. Choose representatives
$x_j$ on $V$ and write $O_i$ for the orbits on $V^*$. The matrix
\[
 U_{ij}=\frac1{|O_i|}\sum_{\lambda\in O_i}\zeta^{\lambda(x_j)}
 \qquad(1\le i,j\le k)
\]
is invertible. A linear dependence of rows gives a function on
$V^*$, vanishing at zero, whose Fourier transform is supported
at zero. Such a function is constant and thus zero. Every row
is a Galois conjugate of the first row since scalars are transitive
on the dual orbits. A rational dependence among entries of the first row would carry
over to every row, giving a vector in the right kernel of $U$.
Thus those entries are linearly independent over $\Q$.
For any scalar $c\ne0$, evaluating $c\lambda$ at $x_j$ is the
same as evaluating $\lambda$ at $cx_j$. Since $c$ permutes the
vector orbits, each row is a permutation of the first.

Suppose $k>1$. Choose two independent vectors in one orbit and
two independent vectors in different orbits. This is possible
since each orbit meets every direction. Some linear automorphism
takes the first pair to the second. Adjoin the negatives of the
two vectors to each pair. Each vector contributes just once for
$p=2$, and otherwise it and its negative contribute equally. In
the latter case divide both normalized sums by two. Each nonzero dual orbit gives twice one entry
of its row for the first pair and the sum of two different entries
for the second. These sets are
disjoint by linear independence. The zero orbit gives $2$ in
both cases, strictly larger, since each nonzero dual orbit spans
$V^*$ and the averages are real. This contradicts
Lemma~\ref{lem:basic}. Hence $k=1$.
\end{proof}

\begin{lemma}\label{lem:scalar}
Suppose an abelian normal $p$-subgroup $P$ of a BI-group has
exponent $p^e$, $e\ge2$, and the conjugation image on $P$ has
order prime to $p$. Then the image acts by scalars.
\end{lemma}
\begin{proof}
For cyclic $P$ this is immediate. Otherwise pass to the quotient by
$p^2P$ and denote the image of $P$ by
$W=(C_{p^2})^s\times(C_p)^{r-s}$ with $r\ge2$, $s\ge1$.
Every subgroup of order $p^s$ is invariant by comparison with $pW$.
When $s<r$, all $s$-spaces in $W[p]$ are invariant and the action
on $W[p]$ is scalar. When $s=r$, each line of $W/pW$ is the image
of a subgroup of order $p^r$. Indeed, adjoin to a lift $x$ of a
generator an $(r-2)$-space in $pW$ meeting $\langle px\rangle$
only in zero.
Hence the action on $W/pW$ is scalar.

For a finite abelian $p$-group the kernel of the automorphism action
on the quotient modulo $p$ is a $p$-group by Burnside's basis theorem.
The same is true on its $p$-torsion, by duality. A scalar of
$\F_p^\times$ lifts to a central scalar of order dividing $p-1$
modulo any power of $p$. Dividing a $p'$-automorphism by this lift
therefore gives the identity if the initial action is scalar.
Apply this first on $W$, then on $P$ using $W/pW=P/pP$.
\end{proof}

\subsection{Sufficiency for an abelian complement}
\begin{proof}[Proof of Theorem~\ref{th:abelian}]
The necessity follows from Proposition~\ref{prop:trans}, the
reducible case preceding it and Lemma~\ref{lem:scalar}. For
sufficiency we may assume $H\ne1$, since the case $H=1$ is abelian.
In either case (a) or (b), every nonidentity element of $H$ acts
without fixed points on $P\setminus\{0\}$. In (a) this follows by reduction modulo $p$,
which is injective on the $p'$-part of the scalar group. In (b)
the fixed space of each $h\in H$ is $H$-invariant since $H$ is
abelian. By irreducibility it is zero or all of $P$, and the
latter occurs only for $h=1$ by faithfulness. The same holds on the
dual. The nonprincipal linear characters of $P$ give irreducible
induced characters of degree $m=|H|$, one per $H$-orbit. This follows
by restriction and the character inner product. Together with the
$m$ linear characters inflated from $H$ they account for the
whole sum of squares, since $m+((|P|-1)/m)m^2=m|P|$. The induced characters vanish outside $P$.

It remains to recover the sums of both degrees from the graph.
We first find a set of $|P|$ vertices which is a coset of $P$
in both descriptions. Identify the two isomorphic graphs, obtaining regular copies
$G_1,G_2$ in their common automorphism group $A$, with normal
$p$-subgroups $P_1,P_2$. Conjugate the copies separately so that
$P_1,P_2$ lie in a common Sylow $p$-subgroup $U$ of $A$.
Every $U$-orbit has size a power of $p$ and is a union of free
$P_i$-orbits. At least one has size $|P|$. Otherwise $p\cdot |P|$ would
divide $m|P|$, contrary to $p\nmid m$.
Write $B$ for such an orbit. It is a single $P_i$-orbit for
each $i$. Taking the same vertex of $B$ as identity in both
copies identifies $B$ with $P$ in each of them.

Let $T$ be the adjacency matrix. In either description the
partition into $P_i$-orbits has a symmetric quotient matrix
$Q_i$ with entries recording the number of neighbors in the
corresponding part. It is a weighted Cayley matrix of $H$.
Although only one part is known to coincide, for $j\ge0$ we have
\[
  \frac1m\tr Q_i^j=(Q_i^j)_{B,B}
   =|B|^{-1}{\bf1}_B^{\,t}T^j{\bf1}_B .
\]
The first equality uses the constant diagonal of every power
of a weighted Cayley matrix. For the second, the normalized
part indicators form the columns of a matrix $U_i$ satisfying
$TU_i=U_iQ_i$ and $U_i^tU_i=I$. Thus $U_i^tT^jU_i=Q_i^j$.
Equality of the traces through degree $m$ determines the
characteristic polynomial by Newton's identities. The quotient
spectra therefore agree, and these give exactly the linear-character
sums by Fourier diagonalization on $H$.

The common adjacency matrix induced on $B$ is a Cayley matrix of $P$
in both descriptions. Its eigenvalue multiset is the multiset
of Fourier sums indexed by the characters of $P$. We remove
one occurrence of the valency for the principal character.
In (b), $\langle H,-I\rangle$ is transitive also on the nonzero
dual vectors, by the fixed-point count used in the proof of
Proposition~\ref{prop:trans}. Inverse characters have equal Fourier
sums. Hence the sum over any one $H$-orbit is $m$ times the average
of the remaining entries. In (a), write $p^e$ for the exponent of
$P$. If $b$ is the eigenvalue belonging to $\lambda$, its orbit
sum is
\[
      \sum_{u\in H}\sigma_u(b),\qquad
      \sigma_u(\zeta_{p^e})=\zeta_{p^e}^{\,u},
\]
identifying $H$ with its scalar image. These sums are exactly the
degree-$m$ character sums on the whole graph. They are determined
in both cases by the common matrix. This proves sufficiency.
\end{proof}

Irreducibility alone does not suffice in part (b). For example,
on $V=\F_3^2$ let a generator of $C_4$ act by
$(x,y)\mapsto(-y,x)$. The two nonzero orbits consist of the axes
and the diagonals, with the origin removed. In $V\rtimes C_4$ take
\[
 S=\{\pm e_1,\pm e_2\},\qquad
 T=\{\pm e_1,\pm(e_1+e_2)\}.
\]
The shear $(x,y)\mapsto(x+y,y)$ of $V$ takes $S$ to $T$.
Applying it in each left coset of $V$ gives a graph isomorphism. The two nonzero orbits on the dual give degree-four characters
by induction. At a nonzero vector their
values are $1,-2$ in one order on the axes and in the opposite
order on the diagonals. Indeed the four terms in the orbit sum
are either $1,1,\zeta,\zeta^{-1}$ or $\zeta,\zeta,\zeta^{-1},\zeta^{-1}$
for a primitive cube root $\zeta$. Consequently $M_4(S)=\{-8,4\}$ and $M_4(T)=\{-2\}$.

\subsection{Generalized dihedral groups}
When $C_2$ acts by inversion we can drop the assumption that the
abelian kernel has prime power order.

\begin{proposition}\label{prop:dihedral}
For every abelian group $A$ of odd order $m$, the group
$A\rtimes C_2$ with inversion action is BI.
\end{proposition}
\begin{proof}
Take two regular copies on the same graph with adjacency matrix $T$.
Write $s_i$ for the column of signs distinguishing the two
$A$-orbits for copy $i$. Their inner product is nonzero, since the
two sets of $m$ positive entries have symmetric difference of
even size, whereas orthogonality would require size $m$.

Let $K$ be the common graph automorphism group. Each $s_i$ spans
the sign space of its regular copy, a space of dimension one.
Orthogonal projection to any irreducible $K$-summand commutes
with that copy and must take $s_i$ to a multiple of itself. Thus
$s_i$ lies in just one such summand. Its isomorphism type occurs
only once, since a second copy would give a second sign line.
Since the two sign vectors are not orthogonal, they lie in the same
summand. The adjacency matrix commutes with $K$ and acts by a
scalar on this summand. The two descriptions therefore give the
same sign eigenvalue. Together with the valency this determines
$M_1$.

For spectral projections $E_u,E_v$ of $T$, the Hermitian form
on complex columns given on the diagonal by
\[
   z\longmapsto
   \tr(E_u\operatorname{diag}(z)E_v\operatorname{diag}(\bar z))
\]
is $K$-invariant, hence by Schur's lemma takes equal values on
the two sign columns of equal norm. In each description Fourier
transformation on the two copies of $A$ gives, per character
$\lambda$ of $A$, the blocks
\[
   T_\lambda=\begin{pmatrix}b_\lambda&c_\lambda\\
    \bar c_\lambda&b_\lambda\end{pmatrix},\qquad
   \operatorname{diag}(s_i)_\lambda=
    \begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Indeed, label the two parts by $a$ and $a\tau$ with $\tau$
the inverting involution. Within the two parts the steps are
inverses and the connection set is symmetric. The sign operator
interchanges the two eigenlines when $c_\lambda\ne0$.
More explicitly, a block contributes
$\tr(E_{u,\lambda}D E_{v,\lambda}D)$ with $D=\operatorname{diag}(1,-1)$.
For two distinct eigenvalues, conjugating by $D$ exchanges the
two rank-one projectors. For a repeated eigenvalue the sole
nonzero projector is the identity.
The form therefore counts ordered pairs of block eigenvalues,
one of each ordering, with a repeated value counted twice when
$c_\lambda=0$. For the principal $\lambda$ the two eigenvalues
are the valency and the sign eigenvalue, so we can remove this
block. The remaining pair sums $2b_\lambda$ give precisely the degree-two
sums by induction from $\lambda$ and its inverse. This proves
the assertion, including the case $m=1$ with no remaining blocks.
\end{proof}

\section{The nilpotent case}\label{sec:nil}

\begin{theorem}\label{th:nil}
A finite nilpotent group is BI if and only if it is abelian or
isomorphic to $Q_8\times A$ for an abelian group $A$ of odd order.
\end{theorem}
\begin{proof}
A finite nilpotent group has a normal subgroup of every order
dividing its order, by taking products of terms of normal series
with prime-order factors in its Sylow subgroups. Thus if it is BI,
every subgroup is normal by Lemma~\ref{lem:basic}. By Dedekind's
classification \cite{Dedekind} (see also \cite[Satz~III.7.12]{Huppert}),
the nonabelian case has the form $Q_8\times C_2^j\times A$ with
$A$ abelian of odd order. If $j>0$, compare the central involution
of $Q_8$ with a generator of an extra $C_2$. Both give matchings,
but only the first lies in the kernel of every linear character.
This is also the case of \cite[Theorem~5.3]{AZ2} in which the two
elements have order two.

For sufficiency the abelian case follows by Fourier diagonalization.
Write $G=Q\times A$, $Q=Q_8$, $m=|A|$ odd, and let $z$ be the
involution of $Q$. Put two regular copies of $G$ on the same graph
with automorphism group $K$. Conjugate them so that their quaternion
factors lie in one Sylow $2$-subgroup $U$ of $K$. The $U$-orbits
have $2$-power sizes divisible by eight and their sizes sum to
$8m$, so one orbit $B$ has size eight. Use one point of $B$ as
origin in both descriptions. The two quaternion factors act
regularly on $B$. Their involutions agree on this orbit, which
is the only place where we need agreement. Indeed the
permutation group induced by $U$ on $B$ has a central involution,
and the centralizer of each regular quaternion group on $B$ is
its opposite regular group, with just one involution.

For any real symmetric $K$-invariant matrix $R$, write
$R_{g,h}=f(g^{-1}h)$ in either description and put
\[
     c_R(a)=f(a)-f(za)\qquad(a\in A).
\]
This function can depend on the description. Its value at $1$
is common to both by the agreement on $B$. Choose unitary realizations of the irreducible representations.
In the regular Fourier decomposition the Hermitian block
$\sum_g f(g)\pi(g)$ occurs $\dim\pi$ times.
The irreducible representations of degree two are $\rho\otimes\lambda$,
where $\rho$ is the unique irreducible representation of $Q$ of
degree two and $\lambda\in\widehat A$.
Their block traces are
\[
        2\sum_{a\in A} c_R(a)\lambda(a),
\]
since the character of $\rho$ vanishes off $\{1,z\}$. In particular
for a spectral projector $E_u$ of $R$, the ranks $r_u(\lambda)$ of
its degree-two blocks satisfy
\begin{equation}\label{eq:nilrank}
        \sum_{\lambda\in\widehat A}r_u(\lambda)=2m c_{E_u}(1).
\end{equation}
Thus the total rank in this formula is common to both descriptions.

We first recover the four eigenvalues of $R$ belonging to the
linear characters trivial on $A$, with their multiplicities. Their restrictions to $B$ span the same
four lines in both descriptions. One is the constant line. The
other three correspond to the three ways of splitting the four
common involution pairs into two sets of two, with opposite signs
on the two sets. Fix one such line, allowing
also the constant line, and write $\alpha$ for the corresponding
character of $Q$. The principal submatrix of $E_u$ on $B$ acts
on this line by
\[
   \frac1m\#\{\lambda\in\widehat A:
          R\text{ has eigenvalue }u\text{ on }\alpha\otimes\lambda\}.
\]
Indeed, extending a unit vector on this line by zero off $B$ gives
equal squared Fourier weights $1/m$ on precisely these $m$ character
lines before projection. The submatrix commutes with the regular
$Q$ on $B$, in which $\alpha$ has multiplicity one. Thus the
displayed number is determined by the common submatrix, so
the two descriptions give the same count.
Since $R$ is real and $|A|$ is odd, the terms with $\lambda\ne1$
occur in distinct inverse pairs. The count is odd precisely when
$u$ is the eigenvalue on $\alpha\otimes1$.

We next consider the degree-two blocks. Suppose first that $f(g)=f(zg)$ for noncentral $g$ in each
description. All degree-two blocks of $R$ are then scalar because
$\rho(z)=-I$. In \eqref{eq:nilrank} each rank is zero or two,
and $\lambda,\lambda^{-1}$ give equal ranks by the trace formula
and symmetry. Every inverse pair of nontrivial characters contributes zero or
four to the total. The total rank is therefore two modulo four precisely at the eigenvalue
on $\rho\otimes1$, which is $\sum_a c_R(a)$. Summing the four sign
eigenvalues gives $4\sum_a(f(a)+f(za))$. Consequently
$\sum_{a\in A}f(a)$ is common to both descriptions for every such
matrix.

Now let $X$ be any symmetric $K$-invariant zero-one matrix with
function $x$, and let $Y$ be the zero-one matrix obtained by reducing
the entries of the ordinary matrix product $X^2$ modulo two. Its
function $y(g)$ records the parity of the number of ordered
factorizations $g=vw$ with $x(v)=x(w)=1$. For noncentral $g$ its
conjugacy class is $\{g,zg\}$. Swapping $v,w$ preserves membership
of the product in this class and has no fixed points, since every
square is central. Hence $y(g)=y(zg)$. The preceding paragraph
applies to $Y$. For $h\in A$ the same swap preserves the product
$h$ itself. Its fixed points correspond to square roots of $h$,
which are $a,za$ for the unique $a\in A$ with $a^2=h$. Thus
\[
        \sum_{h\in A} y(h)
          =\sum_{a\in A}(x(a)-x(za))^2
          =\sum_{a\in A} c_X(a)^2.
\]
This proves that $\sum_a c_X(a)^2$ is the same in both descriptions.
To pass from zero-one matrices to arbitrary real symmetric
$K$-invariant matrices, use the indicators of
the orbits of $K$ on unordered vertex pairs, including the diagonal,
as a basis for the real symmetric invariant matrices. The sum of
two distinct basis elements is again a zero-one matrix. Polarization
and bilinearity therefore show that
$\sum_a c_R(a)c_{R'}(a)$ is common to both descriptions for all
real symmetric $K$-invariant $R,R'$.

It remains to tell which two eigenvalues belong to each block.
For this take the spectral projections $E_u$ of the adjacency matrix.
Fourier orthogonality on $A$ now gives the common quantities
\[
    \sum_{\lambda\in\widehat A}r_u(\lambda)r_v(\lambda)
       =4m\sum_{a\in A} c_{E_u}(a)c_{E_v}(a).
\]
For $u\ne v$ the left side counts the degree-two blocks with
eigenvalues $u,v$, taking one block per character. For $u=v$
subtract \eqref{eq:nilrank} and divide by two to count the blocks
with both eigenvalues $u$. Indeed a rank in a two-dimensional block is $0,1$ or $2$,
and $r(r-1)/2$ selects exactly rank two. The pair sums are precisely the
degree-two character sums. Removing two copies of every such
block spectrum from the adjacency spectrum leaves exactly the
linear character sums. Thus both sets agree.
\end{proof}

\subsection{The group \texorpdfstring{$C_3\times Q_8$}{C3 x Q8}}
By Theorem~\ref{th:nil}, $C_3\times Q_8$ is BI. The entry
for $\mathrm{SmallGroup}(24,11)$ in Table~3 of the arXiv version
of \cite{AZ2} gives the opposite answer, and the group is absent
from the list in Theorem~1.8 there. For this reason we give a
second proof for this group by direct enumeration.

For each connection set let $A$ be its adjacency matrix and form
the multiset
\[
 \mathcal W(A)=\left[\big(A_{x,1},(A^2)_{x,1},(A^3)_{x,1}\big)
                    :x\in G\right].
\]
The three entries count walks of lengths one, two and three
from the identity to $x$. By vertex transitivity we can use
any vertex in place of the identity, so isomorphic graphs give
the same multiset. The unique involution gives one inversion
orbit and the other $22$ nonidentity elements give eleven pairs. Enumerating all $2^{12}=4096$ subsets of these
orbits gives $448$ distinct multisets $\mathcal W(A)$. Within each
class both $M_1$ and $M_2$ are constant. To compute them, use the
four sign characters of $Q_8$ and its degree-two character with
values $2,-2,0$ on $1,-1$ and the remaining elements, respectively.
Tensor each with the three characters of $C_3$, using
$\omega^2=-1-\omega$ for a primitive cube root $\omega$.
The certificate lists the members of every class and its two sets
of sums. Constancy suffices even if a class contains several
isomorphism types.

\subsection{Normal prime-power factors}
\begin{proposition}\label{prop:fitting}
Let $P=O_p(G)\ne1$ be the largest normal $p$-subgroup of a BI-group.
If $P$ is cyclic, a Sylow $p$-subgroup of $G$ is cyclic or, when
$|P|=2$, possibly generalized quaternion. Otherwise $P$ is Sylow
and is either $Q_8$ or abelian. In the abelian case the action on
$P$ is scalar or $P$ is elementary abelian with the action transitive
up to sign.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:basic} every subgroup of order $|P|$ is normal,
so $P$ is unique of its order. In a Sylow $p$-subgroup containing
$P$, every smaller subgroup extends to one of order $|P|$, by
the normalizer condition. If $P$ is cyclic there is therefore
a unique subgroup of order $p$. The standard unique-subgroup
theorem for $p$-groups \cite[Theorem~4.10]{Conrad} gives the stated
possibilities, since generalized quaternion groups have several
subgroups of order four. If $P$ is noncyclic it must be Sylow.
Otherwise a $p$-subgroup containing it with index $p$ would be
noncyclic with a unique maximal subgroup. For an abelian normal
Sylow subgroup the conjugation image has order prime to $p$, so
Section~\ref{sec:modules} gives the assertion about its action.

Suppose $P$ is nonabelian and induct on $|G|$. The nonzero
elementary abelian subgroup $Z(P)[p]$ is normal and is smaller
than a Sylow subgroup. By Section~\ref{sec:modules} its lines are
normal. By Lemma~\ref{lem:basic} every subgroup $C$ of order $p$ is
therefore normal. It lies in the normal Sylow subgroup $P$ and
is central in $P$, since $|\Aut(C)|=p-1$. In the BI-group $G/C$,
the normal Sylow subgroup $P/C$ is abelian or $Q_8$ by induction.
If $C$ is unique, the unique-subgroup theorem leaves only the
generalized quaternion case, and orders above eight are impossible
since then $P/C$ is nonabelian dihedral.

Otherwise choose $C$ avoiding a fixed nonidentity commutator in
$P$. Then $P/C=Q_8$. Lifts $x,y$ of the usual generators have
squares differing by an element of $C$, so both squares commute
with $x,y$ and are central. Hence $P/Z(P)$ is elementary abelian
of order four and $P'$ is generated by the involution $[x,y]$.
In $G/P'$ the abelian Sylow $2$-subgroup $P/P'$ of order eight
has the invariant line $CP'/P'$. If it is elementary abelian
this rules out irreducibility. Otherwise Lemma~\ref{lem:scalar}
applies. In either case the action is scalar and hence trivial,
since the conjugation image has odd order and the unit group
modulo a power of two is a $2$-group. By
Schur--Zassenhaus this central Sylow subgroup is a direct factor.
Thus some linear character of $G$ is nontrivial on $C$, whereas
all are trivial on $P'$, contradicting Lemma~\ref{lem:basic}.
\end{proof}

\subsection{A quaternion extension}\label{sec:quaternion}
The action of the complement matters even after the initial
restrictions of Theorem~\ref{th:main}. Put
\[
 B=Q_8\rtimes\langle v\rangle,\qquad v^3=1,\qquad
 i\mapsto j\mapsto k\mapsto i
\]
where the cycle is conjugation by $v$ and $k=ij$. This is
$\mathrm{SL}_2(3)$, known to fail BI \cite[Proposition~5.4]{AZ2}.
Its quotient by $\langle -1\rangle$ is $A_4$, which is BI by
Theorem~\ref{th:abelian}. Thus rule~(i) constructs $B$ from $A_4$.
The normal Sylow $2$-subgroup of $B$ is $Q_8$ and $O_3(B)=1$. The only proper
nontrivial normal subgroups are $\langle-1\rangle$ and $Q_8$,
each unique of its order. Indeed a normal subgroup mapping onto $B/Q_8$ contains some
$xv$ with $x\in Q_8$, and hence contains $[Q_8,xv]$. Modulo
$\Phi(Q_8)=\langle -1\rangle$, conjugation by $xv$ cycles the
three nonzero vectors. Its difference from the identity is
invertible, so $[Q_8,xv]$ maps onto $Q_8/\Phi(Q_8)$ and equals
$Q_8$. Within $Q_8$ the
three subgroups of order four are permuted transitively.
Thus the initial restrictions allow $B$.

Write $U=\{i,j,k\}$ and take $S=(-U)v\cup Uv^{-1}$ and $T=(-1)S$.
These are inverse-closed. From $xv^a$ the $S$-neighbors are
$xu v^{a+1}$ for $u\in -U$ and $xu v^{a-1}$ for $u\in U$,
since conjugation by $v$ permutes $U$. Hence $xv^a\mapsto xv^{-a}$
is an isomorphism to the graph for $T$.

The unique irreducible representation of $Q_8$ of degree two
is invariant under $B$ and extends to $B$ since $B/Q_8$ is cyclic. Its determinant is trivial on $Q_8$.
Twisting changes the determinant by a square, and squaring
permutes the characters of $C_3$. We may therefore choose the
extension to have determinant one. In this extension the elements of $S$ have trace $-1$. They have
order three, and their matrices are nonidentity since they induce
a nontrivial permutation of the quaternion axes. For example,
$(-iv)^3=(-i)(-j)(-k)=1$ and the remaining cases follow by
conjugation and inversion. The two eigenvalues are the two
nontrivial cube roots of unity. The elements of
$T$ then have trace $1$. The three twists exhaust the degree-two
characters, since the irreducibles inflated from $A_4$ account
for the other twelve in the sum of squares. For a twist by a character with value $\omega$ at $v$,
the sum over $S$ is $-3(\omega+\omega^{-1})$ and the sum over
$T$ is its negative. Letting $\omega$ run over the cube roots
of unity gives
\[
 M_2(S)=\{-6,3\},\qquad M_2(T)=\{-3,6\}.
\]

\begin{corollary}\label{cor:q8}
If a BI-group has a normal Sylow subgroup $Q\simeq Q_8$, then
$Q$ is a direct factor.
\end{corollary}
\begin{proof}
By Schur--Zassenhaus write $G=Q\rtimes H$ with $|H|$ odd.
The image of $H$ in $\Aut(Q)\simeq S_4$ has order one or three.
In the latter case the kernel $C_H(Q)$ is normal in $G$, since
it is normal in $H$ and centralizes $Q$. The quotient is $B$,
as all subgroups of order three in $S_4$ are conjugate. This
contradicts Lemma~\ref{lem:basic}.
\end{proof}

\section{Nonabelian minimal normal subgroups}
We shall show that a nonabelian minimal normal subgroup would have
to be simple. Factoring out its centralizer would then give an
almost simple BI-group. The rest of the section rules out these
groups.

\begin{proposition}\label{prop:one}
Let $N$ be a nonabelian minimal normal subgroup of a BI-group $G$.
Then $N$ is simple.
\end{proposition}
\begin{proof}
Write $N=S_1\times\cdots\times S_b$, with isomorphic nonabelian
simple factors transitively permuted by $G$. For every irreducible
of $G$ the fixed fraction of $S_1$ is a multiple of $1/b$.
Indeed the constituents upon restriction to $N$ form a single
orbit with equal multiplicities. If one tensor constituent has $j$
trivial factors, so do all its conjugates. By transitivity the first
factor is trivial in a fraction $j/b$ of the constituents, and
these are precisely the constituents fixed by $S_1$.

Suppose $b\ge2$. Identify $S_1,S_2$ with $S$ and compare $S_1$
with their diagonal subgroup. Choose a nonprincipal irreducible
$\eta$ of $S$, of degree $d\ge2$. Take an irreducible of $G$
lying above $\eta\otimes\eta^*\otimes 1\otimes\cdots\otimes 1$.
Choose a constituent of the restriction to $N$ uniformly.
The two indices at which its tensor factors are nontrivial are
uniformly distributed on the orbit of $\{1,2\}$. This orbit is the
edge set of a regular graph of degree $e$ on $b$ points. The
probability of the pair $\{1,2\}$ itself is $\mu=2/(be)$.
The probability that neither index occurs is $1-4/b+\mu$.
When exactly one occurs there are no diagonal invariants.
For the pair $\{1,2\}$, Schur's lemma gives a fixed line if the
two factors are dual and no fixed vector otherwise. Thus the
average fixed fraction $\xi$ among the constituents supported on
this pair satisfies $0<\xi\le1/d^2$. The strict inequality follows
from the constituent we started with. Hence $b$ times the diagonal
fixed fraction is
\[
              b-4+\frac{2(1+\xi)}{e}.
\]
The last summand is nonintegral for $e=1,2$ and is strictly
between zero and one for $e\ge3$. This contradicts
Lemma~\ref{lem:basic}. Thus $b=1$.
\end{proof}

\begin{proposition}\label{prop:psl}
No BI-group has a normal subgroup $S\simeq\PSL_2(q)$ for
$q\ge7$ odd.
\end{proposition}
\begin{proof}
Write $\epsilon=1$ for $q\equiv1\pmod4$ and $-1$ otherwise.
Take the even-order maximal torus $T$ of order
$t=(q-\epsilon)/2\ge4$. Its normalizer is dihedral of order $2t$.
Let $K$ be generated by $T^2$ and one reflection. Both $K,T$
have order $t$. All involutions are conjugate in $S$. Also
automorphisms take $T$ to conjugates of $T$, since a generator
of order $t$ is semisimple and lies in a torus of the same type.
One can see this by using the diagonal subgroup and the group
of elements of norm one in $\F_{q^2}^{\times}$, modulo $\{\pm I\}$.

We derive the entries of the character table needed to compare
$K$ and $T$ (see also \cite[Chapter~5]{Bonnafe} for the character
table of $\mathrm{SL}_2(q)$).
Write $T_\delta$ for a split ($\delta=1$) or nonsplit
($\delta=-1$) torus, $t_\delta=(q-\delta)/2$. The eigenlines of
a lift determine the torus of a nonidentity semisimple element
uniquely. The normalizer either fixes or interchanges the two lines,
so has order $2t_\delta$. The centralizer has order $t_\delta$
except at the involution, when it has order $2t_\delta$. Hence
a sum over all nonidentity elements in tori of type $\delta$,
divided by $|S|$, is the sum over $T_\delta^\#$ divided by
$2t_\delta$ for any class function.

The projective permutation character minus one is irreducible
by double transitivity. It has degree $q$, value $\delta$ on
$T_\delta^\#$ and value zero on nonidentity unipotents.
For each nonprincipal character $\theta$ of $T_\delta$ there
is a virtual character $X_{\delta,\theta}$ with the following
values, where $u$ is a nonidentity unipotent element.
\[
\begin{array}{c|cccc}
 &1& u & z\in T_\delta^\# & z\in T_{-\delta}^\#\\ \hline
 X_{\delta,\theta}&q+\delta&\delta&
 \delta\big(\theta(z)+\theta(z)^{-1}\big)&0
\end{array}
\]
For $\delta=1$, inflate $\theta$ to a point stabilizer and
induce to $S$. For $z\in T_1^\#$ the two fixed projective points
contribute $\theta(z)$ and $\theta(z)^{-1}$. A nonidentity unipotent fixes just one point and
contributes $1$.
For $\delta=-1$, let $U$ be the upper unitriangular subgroup
and choose one representative from each of the two orbits
of the square scalars on the nontrivial additive characters of $U$. Add their inductions
from $U$ and subtract $\operatorname{Ind}_{T_{-1}}^S\theta$.
Indeed a nonidentity unipotent has centralizer of order $q$ and
its class meets $U$ in a square-scalar orbit, by conjugation by
the point stabilizer. The two additive sums together give the sum
of a nontrivial additive character over $\F_q^\times$, namely $-1$.
On a nonsplit element the induction from the torus gives the
two inverse values. At an involution the single value
has multiplicity two, by the centralizer order. The degree is
$2|S|/q-|S|/t_{-1}=q-1$.

There are $q^2-1$ nonidentity unipotents, from the $q+1$ choices
of their unique fixed point. Using the preceding torus weights
and orthogonality on the cyclic tori gives
\[
 \langle X_{\delta,\theta},X_{\delta',\eta}\rangle
 =
 \begin{cases}
 0&\delta\ne\delta',\\
 \mathbf1_{\theta=\eta}+\mathbf1_{\theta=\eta^{-1}}&
       \delta=\delta'.
 \end{cases}
\]
In the second line the identity and unipotents contribute
$2/t_\delta$, exactly the correction for omitting the identity
of the torus. The same calculation gives zero inner product
with the principal and degree-$q$ characters. Thus the
nonquadratic labels up to inversion give irreducibles.

Let $\theta$ be the unique character of order two of the even-order
torus. The corresponding virtual character $X$ has squared norm two and is a signed sum of two
distinct irreducibles. To see the signs and values, use the
orthonormal family consisting of the characters already found and
$X/\sqrt2$. At the identity its squared values sum to
\[
 1+q^2+\tfrac12\sum_{\delta=\pm1}(t_\delta-1)(q+\delta)^2=|S|.
\]
At $z\in T_\delta^\#$ they sum to
\[
 2+\tfrac12\sum_{\theta\ne1}
       |\theta(z)+\theta(z)^{-1}|^2
   =t_\delta(1+\mathbf1_{z^2=1})=|C_S(z)|.
\]
By column orthogonality these sums exhaust the available squared
norms. Thus the orthogonal combination of the two constituents of
$X$ vanishes on all these columns. At the identity positivity of
degrees forces both signs in $X$ to be positive and both degrees
equal. Each constituent consequently has half the displayed
values of $X$ on these columns. There can be no further irreducible,
since it would vanish at the identity.

Averaging over $T=T_\epsilon$ now gives the following possibilities
for the nonprincipal fixed fractions.
\[
 \frac{q+\epsilon(t-1)}{qt},\qquad
 \frac1t,\qquad
 \frac{q-\epsilon}{(q+\epsilon)t}.
\]
Choose a faithful $\theta$. Its degree-$(q+\epsilon)$ character
has sum $-2\epsilon$ over $(T^2)^\#$ and value $-2\epsilon$
on every involution. Hence its $K$-fixed fraction is
\[
 \frac{q+\epsilon-2\epsilon-\epsilon t}{(q+\epsilon)t}.
\]
Here the $t/2$ reflections contribute $-\epsilon t$.
For $\epsilon=1$ this gives $1/(q+1)$, smaller than each of the
three fractions for $T$. For $\epsilon=-1$ it gives $3/(q-1)$,
larger than each of those three fractions and less than one.
An automorphism carries the cyclic torus to a conjugate and
preserves the order of its labels under transport. It also
preserves the unique involution class. The calculation of the
$K$-fraction therefore persists on every automorphic conjugate
of the chosen character. Consequently every irreducible of $G$ above it has this same
$K$-fraction.
For $T$, every irreducible of $G$ has fraction one or an average
of the displayed fractions by Clifford theory. This violates
Lemma~\ref{lem:basic}.
\end{proof}

\subsection{Unions of cycles}
We shall make two comparisons. In each, both connection sets have
size two and both graphs are disjoint unions of cycles of the same
length. For the
first comparison we need an observation about character values
modulo a prime above $2$ in the ring of cyclotomic integers
$\Z[\zeta_{|G|}]$. Fix such a prime. If $u$ has odd prime order
$p$, its column of ordinary character values cannot agree modulo
that prime with the identity column or the column of a
nonconjugate $u^{-1}$. Indeed put $D=\langle u\rangle\times P$,
with $P$ a Sylow $2$-subgroup of $C_G(u)$. Induce to $G$ the
linear characters of $\langle u\rangle$ extended trivially on $P$.
For a linear character $\lambda$ of $\langle u\rangle$, extended
to $D$ in this way, the induction formula reads
\[
  (\operatorname{Ind}_D^G\lambda)(u)
   =[C_G(u):D]\sum_{v\in u^G\cap\langle u\rangle}\lambda(v).
\]
Here $u^G\cap D$ lies in $\langle u\rangle$ by order, and the index
is odd. Thus the induced values at $u$ give the Fourier transform
of the indicator of $u^G\cap\langle u\rangle$ multiplied by
$[C_G(u):D]$, which is one in the residue field. The column at
$u^{-1}$ gives the transform of the corresponding indicator. At $1$ all induced values
are $[G:D]$, so the inverse transform is supported at $1$.
The Fourier matrix is invertible modulo the prime since $p$ is odd.
Disjoint supports with a nonzero transform on the $u$ side
cannot give identical transforms.
Congruence of all irreducible values would imply congruence of the
induced values by integral decomposition, proving the observation.

\begin{lemma}\label{lem:cycle}
If a BI-group contains a dihedral subgroup of order $2p$,
$p$ an odd prime, it has no element of order $2p$.
\end{lemma}
\begin{proof}
Two generating reflections $a,b$ give a disjoint union of
$2p$-cycles. So would an inverse pair $x,x^{-1}$ for an element
of order $2p$. Since $a,b$ are conjugate, for every irreducible
$\chi$ there must be an irreducible $\psi$ of the same degree with
$\chi(x)+\chi(x^{-1})=2\psi(a)$. Write $x=tu$ as a product of
commuting elements of orders two and $p$. Modulo the prime above
$2$, the two terms on the left reduce to $\chi(u),\chi(u^{-1})$
by simultaneous diagonalization. The column observation shows
$u$ is conjugate to its inverse.

An element inverting $u$ has an odd power $h$ of $2$-power order
still inverting $u$. Its conjugation action on the involutions of
$C_G(u)$ has a fixed point $t'$, since this is an odd-sized set
by inverse pairing. Now $x'=t'u$ is conjugate to its inverse.
Repeating the cycle comparison and cancelling two gives
$\chi(x')=\psi'(a)$ for a character $\psi'$ of the same degree.
Since the eigenvalues at an involution are $\pm1$, reduction
gives $\chi(u)\equiv\psi'(1)=\chi(1)$ for every $\chi$. This
contradicts the comparison with the identity column above.
\end{proof}

For the second comparison take either $\{x,x^{-1}\}$ with $x$
of order four, or two distinct commuting involutions. In the first
case the generated subgroup is cyclic of order four and in the
second it is a Klein four-group. In either case the graph on each
coset is a $4$-cycle.

\begin{lemma}\label{lem:special}
Neither $\PSL_3(4)$ nor a Suzuki group $S={}^2B_2(q)$,
$q=2^{2b+1}\ge8$, can be the socle of an almost simple BI-group $J$.
\end{lemma}
\begin{proof}
For $S=\PSL_3(4)$ we have $|\Out(S)|=12$ \cite[p.~23]{Atlas}.
The factors $3,2,2$ come from diagonal, field and graph
automorphisms, respectively. The irreducible character degrees,
with multiplicities, are
\[
             1,\ 20,\ 35,\ 35,\ 35,\ 45,\ 45,\ 63,\ 63,\ 64.
\]
For completeness we compute the degrees in the class algebra.
We generate $S$ by elementary matrices in its action on the
projective plane and let $C$ run over the conjugacy classes. With $\underline C$ denoting
a class sum, form
\[
  \sum_C \frac{|S|}{|C|}\,\underline C\,\underline{C^{-1}}.
\]
This is the commutator sum of Section~\ref{sec:test}. Its eigenvalues
in the center are $|S|^2/d^2$, one per irreducible of degree $d$.
The accompanying certificate gives the integer matrix and its
characteristic polynomial. The character of degree $20$
is the permutation character on the $21$ projective points
minus the principal character, by double transitivity.
A single unipotent Jordan block of size three has order four
and fixes one point. Two distinct commuting transvections,
for instance $I+e_{12}$ and $I+e_{13}$, each fix five points.
The sums in that degree are respectively $0$ and $8$.

This discrepancy survives in $J$. Above the invariant degree-$20$
character, choose any irreducible of $J$. Its restriction is $e$
copies of that character, with $e^2\le[J:S]\le12$ by induction
and reciprocity. In degrees $20,40,60$ no other restriction is
possible, since none of $35,45,63,64$ divides any of these degrees
and inflated degrees are at most $\sqrt{12}$.

For the Suzuki group put $r=\sqrt{2q}$. The smallest nonprincipal degree is $r(q-1)/2$,
attained precisely by $W_1,W_2$. On involutions they take value $-r/2$, and on elements
of order four they take values $\pm ir/2$. These are the entries
of Suzuki's character table \cite{Suzuki}, reproduced in
\cite[Table~4.2.1, p.~71]{Schwabrow}. A Sylow $2$-subgroup contains elements of order four and has
at least two distinct involutions in its center \cite{Wilson}. The outer automorphism group is cyclic of odd
order $2b+1$ \cite{Wilson}. Thus both characters are invariant
and extend to $J$. For the extension assertion, let $xS$ generate $J/S$ of order
$m$ and let $A$ implement conjugation by $x$ on a representation
$\rho$ of $S$. Schur's lemma makes $A^m\rho(x^m)^{-1}$ scalar.
Rescaling $A$ over $\C$ gives $A^m=\rho(x^m)$, as required. All characters of this
degree in $J$ restrict to one of the two, by minimality and
cyclicity. Again the $4$-cycle sums differ, being $0$ and $-r$.
\end{proof}

\subsection{The other finite simple groups}
\begin{lemma}\label{lem:list}
Except for the groups in Lemma~\ref{lem:special} and the groups
$\PSL_2(q)$, every nonabelian finite simple group contains
both a dihedral subgroup of order $2p$ and an element of order
$2p$ for some odd prime $p$.
\end{lemma}
\begin{proof}
Use the classification of finite simple groups, with the
classical models, small isomorphisms and root subgroups as in
\cite{Wilson,Carter}. The finite simple groups with no element of
order six were determined independently by Fletcher, Stellmacher
and Stewart \cite{FSS}, Gordon \cite[p.~235]{Gordon} and Podufalov
\cite{Podufalov}. We need only that the nonabelian ones are among
the groups $\PSL_2(q)$ of either characteristic, the groups
$\PSL_3(q)$ and $\mathrm{PSU}_3(q)$ in even characteristic, and the
Suzuki groups. Outside these cases it suffices to find
a subgroup isomorphic to $\mathfrak S_3$, since we can then take
$p=3$.

\begin{itemize}
\item Alternating groups of degree at least seven contain
$\mathfrak S_3$ by correcting the sign on two spare letters.
The smaller nonabelian simple alternating groups are
$\PSL_2(4)$ and $\PSL_2(9)$. The sporadic groups and the Tits
group contain $A_5$ \cite[Remark~6.5]{CCM}, and hence
$\mathfrak S_3$.
\item In special linear or unitary groups of dimension at least
three, use signed permutation matrices on three coordinates,
$\sigma\mapsto\operatorname{sgn}(\sigma)P_\sigma$, and the identity
on the rest. Take the usual identity Hermitian form in the unitary
case. The subgroup survives central quotients.
\item For the two dimension-three families in even characteristic
there is an additional argument. Put $M=q-1$ in the linear and
$M=q+1$ in the unitary case. Apart from the excluded $\PSL_3(4)$
and the cases $\PSL_3(2)\simeq\PSL_2(7)$ and nonsimple $\mathrm{PSU}_3(2)$, $M/\gcd(3,M)>1$.
Choose a prime $p$ dividing this quotient. The upper block
$\mathrm{SL}_2(q)$ or $\mathrm{SU}_2(q)\simeq\mathrm{SL}_2(q)$
embeds and has a dihedral subgroup of order $2p$, by its torus
normalizer. The commuting diagonal matrices
$\operatorname{diag}(a,a,a^{-2})$, with $a$ in the cyclic group
of order $M$ in the corresponding field, have projective image
of order $M/\gcd(3,M)$. An element of order $p$ in this image times
a block involution has order $2p$.
\item In the symplectic groups on at least four coordinates
choose an order-three element $a$ of $\mathrm{SL}_2(q)$.
On two symplectic planes the element $(a,a^{-1})$ and the
interchange of the planes generate $\mathfrak S_3$, also
projectively. For orthogonal groups of Witt index at least three
use a pair of totally isotropic dual three-spaces with action
$A,A^{-t}$ for $A\in\mathrm{SL}_3(q)$. The image lies in
$\Omega$ by perfectness, and the signed permutations survive
projectivization. The smaller ranks reduce to the linear,
unitary or symplectic cases by the usual low-rank isomorphisms.
\item In untwisted types $G_2,F_4,E_6,E_7,E_8$ use a closed
$A_2$ root subsystem (long roots in $G_2$), giving the image
of $\mathrm{SL}_3(q)$ modulo a central subgroup. The small
derived group $G_2(2)'$ is $\mathrm{PSU}_3(3)$.
The triality groups $ {}^3D_4(q)$ contain $G_2(q)$
\cite{Triality,Wilson}, and $ {}^2E_6(q)$
contains $F_4(q)$ \cite[Table~10]{Craven}.
For $q=2^{2a+1}$ the defining endomorphism for $ {}^2F_4(q)$
is the $(2a+1)$-st power of the one defining $ {}^2F_4(2)$.
Every point fixed by the latter is fixed by that power. In
particular the Tits group $ {}^2F_4(2)'$ is contained in the
large Ree groups.
\item For the small Ree groups $ {}^2G_2(q)$,
$q=3^{2b+1}\ge27$, an involution centralizer is
$C_2\times\PSL_2(q)$ \cite[Theorem~1(5)]{Ree}.
Take an odd prime $p$ dividing $(q-1)/2$, which is odd and
greater than one. The split torus normalizer supplies the
dihedral subgroup and the first factor supplies a commuting
involution. The small derived group $ {}^2G_2(3)'$ is
$\PSL_2(8)$ \cite[Theorem~1(9)]{Ree}.
\end{itemize}
This exhausts the families.
\end{proof}

\subsection{The groups \texorpdfstring{$\PSL_2(2^f)$}{PSL2 in even characteristic}}
\begin{proposition}\label{prop:even}
For $q=2^f\ge4$, no group $S\le J\le\Aut(S)$ with
$S=\PSL_2(q)$ is BI.
\end{proposition}
\begin{proof}
Suppose $J$ is BI. Here $S=\mathrm{SL}_2(q)$ and $J=S\rtimes H$,
where $H$ is a subgroup of the field automorphism group
\cite{Wilson}. Write $h=|H|$, so $h$ divides $f$.
Since $J'=S$, we have $\gcd(h,|S|)=1$. Indeed a common prime
would give subgroups of that order inside $S$ and in the field
complement. Only the former is in the kernel of every linear
character, contradicting Lemma~\ref{lem:basic}. In particular
$h=1$ for $f=2,3$.

Let $T=\langle t\rangle$ be a nonsplit torus of order $m=q+1$.
Write $\zeta=\exp(2\pi i/m)$. We first compute the character
values we shall use on $T$ and its double cosets. Nonidentity elements of $S$
are either unipotent involutions or have two distinct eigenvalues
in $\F_{q^2}$. The involutions form one class with centralizers
of order $q$. A nonsplit element has centralizer its torus, the
norm-one group of the quadratic extension. Its class meets $T$ in an inverse pair. Each element of
$N_S(T)\setminus T$ is an involution acting on $T$ by inversion. These descriptions
follow from the two-dimensional eigenvalue model, with the
field involution realizing inversion. In particular distinct
conjugates of $T$ intersect trivially.

For $j\ne0\bmod m$ put $\lambda_j(t)=\zeta^j$. The degree-$q-1$
characters $\theta_j$, indexed up to change of sign, have values
\[
 \theta_j(t^i)=-\zeta^{ij}-\zeta^{-ij}\quad(i\not\equiv0\bmod m),
 \qquad \theta_j(u)=-1\quad(u\text{ an involution}),
\]
and vanish at nonidentity split semisimple elements. Indeed take
the difference of the induction of any nontrivial linear character
of the upper unipotent group and $\operatorname{Ind}_T^S\lambda_j$.
The induction formula gives these values and degree $q-1$.
Its squared norm is
\[
 \frac{(q-1)^2+q^2-1}{q(q^2-1)}
 +\frac{1}{2m}\sum_{i=1}^{m-1}|\zeta^{ij}+\zeta^{-ij}|^2
 =\frac2m+\frac{2m-4}{2m}=1.
\]
Thus this virtual character of positive degree is irreducible.
Restriction to $T$ distinguishes the indices up to sign and gives
$\dim V_{\theta_j}^T=1$.
The remaining characters are the principal and degree-$q$
characters from the projective line and the degree-$(q+1)$
inductions of nontrivial split torus characters extended trivially
over the upper unipotent group. The two Borel double cosets give
inner product $\mathbf1_{\lambda=\mu}+\mathbf1_{\lambda=\mu^{-1}}$
for the latter inductions, by Mackey's formula. Counting inverse
pairs gives $(q-2)/2$ of them. The squares of these degrees and
those of the $q/2$ characters $\theta_j$, together with $1,q^2$,
sum to $|S|$.

Put $W=\langle 2^{f/h}\rangle$ in $(\Z/m)^\times$. It has order
$2h$ and contains $-1$, since $2^f\equiv-1$ and the smaller
positive powers of $2$ up to exponent $f-1$ are neither sign.
Field automorphisms act on the labels of $\theta_j$ by these
powers up to inversion, by the eigenvalue formulas. By Clifford
theory and extension across cyclic quotients, the characters of $J$
of degree $d=h(q-1)$ restrict precisely to the sums
$\Theta_j$ over full field orbits of length $h$ on the $\theta_j$.
Indeed $q$ and $q+1$ are each coprime to $q-1$ and greater
than $h$. The principal character of $S$ gives only linear
characters of $J$. For a full orbit the sum on $\{t,t^{-1}\}$ is
\[
 \alpha_j=\Theta_j(t)+\Theta_j(t^{-1})
          =-2\sum_{w\in W}\zeta^{jw}.
\]

We need two facts about these sums. There is a unit $a$ modulo
$m$ outside $W$, and $\alpha_1=\alpha_j$ for a full orbit implies
$j\in W$. For $h=1$ these assertions follow
from $m\ge5$ odd and equality of cosines. Otherwise $f\ge4$.
By Zsigmondy's theorem \cite{Zsig} choose a prime $r$ with
$\operatorname{ord}_r(2)=2f$. The exceptional exponent six
does not occur. Since $2^f$ has order two modulo $r$, we have
$r\mid 2^f+1$. Write $m=r^b M$, $r\nmid M$. Reduction modulo
$r$ is injective on $W$. Since $r-1\ge2f\ge2h$ and
$m>2h+1$, one has $\varphi(m)>2h$. Indeed equality would
require $b=1$, $M=1$ and $m=2h+1$.

Write $\zeta=\xi\eta$ with $\xi,\eta$ primitive of orders
$r^b,M$. A relation $\sum_{i=0}^{r^b-1}c_i\xi^i=0$ over
$\Q(\eta)$ has coefficients constant along each residue class
modulo $r^{b-1}$. This follows from the cyclotomic polynomial
$\Phi_{r^b}$, which remains irreducible by coprimality.
Apply it to the difference of the two orbit sums. If $b\ge2$, each residue class modulo $r^{b-1}$ with index
nonzero modulo $r$ has at most two occupied positions. Each of
the two orbits contributes at most one by injectivity modulo $r$
when $r\nmid j$, and the second contributes none there if $r\mid j$.
Since there are $r>2$ positions and all coefficients agree, they
are zero. If $b=1$ and $r\nmid j$,
the coefficient at zero vanishes and so do all the others.
If $b=1$ and $r\mid j$, the second sum contributes only at
index zero. The first contributes at $2h$ distinct nonzero indices.
Since the coefficients at all nonzero indices must agree, we
would have $2h=r-1$. Comparing indices $1$ and $-1$ then gives
$\eta=\eta^{-1}$, so $M=1$ since $M$ is odd. This is the equality
case excluded above.
In every possible equality the term at exponent $1$ from the
first orbit thus has a matching term $jw\equiv1\bmod r^b$
with $\eta^{jw}=\eta$. This gives $jw\equiv1\bmod m$ as desired.

Now keep the edges between distinct cosets of $T$ fixed and
change the edges within each coset. For $x\in S\setminus T$ put
$D=TxT\cup Tx^{-1}T$ and $\beta_j(D)=\sum_{g\in D}\Theta_j(g)$.
These sums lie in $m\Z[\zeta]$. Outside the normalizer, a single
double coset contributes
$m\sum_{v\in T}\Theta_j(vx)$ by trivial intersection and cyclicity
of trace. If $x\in N_S(T)\setminus T$, the double coset is
$N_S(T)\setminus T$ and consists of $m$ involutions.

The connection sets
\[
    \{t,t^{-1}\}\cup D,\qquad \{t^a,t^{-a}\}\cup D
\]
give isomorphic graphs on $J$. Fixing a representative $b$ of
each left coset of $T$, use $bt^i\mapsto bt^{ai}$. The external
connections are complete between the corresponding pairs of cosets
because $D$ is bi-invariant. Thus for each $D$ some full orbit
$j$ satisfies
\[
             \alpha_1+\beta_1(D)=\alpha_{aj}+\beta_j(D).
\]
The difference $\alpha_1-\alpha_{aj}$ belongs to $m\Z[\zeta]$
by the divisibility of the two $\beta$ sums. It also belongs to
$2\Z[\zeta]$ by the formula for $\alpha_j$. Since $m$ is odd,
$(\alpha_1-\alpha_{aj})/2$ belongs to $m\Z[\zeta]$.
It is a difference of two sums of $2h$ roots of unity, so all
its conjugates have absolute value at most $4h<m$. This inequality
holds directly for $f=2,3$, and follows from $4f<2^f+1$
after checking $f=4$ and then inducting. The norm of a nonzero
algebraic integer is at least one in absolute value, so division
by $m$ forces $\alpha_1=\alpha_{aj}$. We proved above that this
requires $aj\in W$. Thus $j\in a^{-1}W$ for every $D$.

We have obtained $\beta_1(D)=\beta_{a^{-1}}(D)$ for every such $D$.
The functions
\[
      F_j(x)=m^{-1}\sum_{v\in T}\Theta_j(vx)
\]
are bi-$T$-invariant and inverse symmetric since the characters
are real. Their sums on $D$ equal $\beta_j(D)$, and their
common value on $T$ is $h$. Therefore $F_1=F_{a^{-1}}$ on $S$.
Yet the two functions are nonzero and orthogonal, since averaging
over $T$ leaves each in the matrix-coefficient spaces of its
own disjoint family of irreducibles. Explicitly, on each constituent
with representation $\pi$ the contribution is
$\tr(P_T\pi(x))$ with $P_T=m^{-1}\sum_{v\in T}\pi(v)$.
That projector has rank one. Schur orthogonality separates the
two families because $a\notin W$. This contradiction proves
the proposition.
\end{proof}

Zallaghi \cite{MO} asked whether $A_5$ is BI. For $q=4$ the
construction gives a small counterexample. In $A_5$ take $t=(1\,2\,3\,4\,5)$, $x=(1\,2\,3)$,
$T=\langle t\rangle$ and $D=TxT$. The $25$ elements form an
inverse-closed set containing five involutions, ten elements of
order three, and ten elements conjugate to $t^2$. The Cayley graphs with connection sets
$D\cup\{t,t^{-1}\}$ and $D\cup\{t^2,t^{-2}\}$ are isomorphic by
the preceding construction. The two degree-three characters
take values $-1,0$ on elements of order two and three, and
$(1\pm\sqrt5)/2$ on the two classes of order five, in opposite
orders. The two sets of sums are
\[
       \{1-4\sqrt5,\,1+4\sqrt5\},\qquad
       \{1-6\sqrt5,\,1+6\sqrt5\}.
\]
The accompanying program checks the class counts and the
isomorphism on all unordered pairs of vertices.

\begin{theorem}\label{th:solvable}
Every finite BI-group is solvable.
\end{theorem}
\begin{proof}
Proceed by induction on the order. The quotient by a minimal
normal subgroup $N$ is BI by Lemma~\ref{lem:basic}. If $N$ is
abelian the claim follows. Otherwise Proposition~\ref{prop:one}
makes $N$ nonabelian simple. The quotient by $C_G(N)$ is BI
and lies between $N$ and $\Aut(N)$. Lemmas~\ref{lem:cycle}
and \ref{lem:list} exclude every case except those in
Lemma~\ref{lem:special} and the groups $\PSL_2(q)$. The former
are excluded by that lemma. The latter are excluded by
Propositions~\ref{prop:psl} and \ref{prop:even}, using
$\PSL_2(5)\simeq\PSL_2(4)$.
\end{proof}

\section{An integer criterion}\label{sec:test}
We first consider condition (b) of Theorem~\ref{th:main}.
For two connection sets $S,T$ we want a nonnegative integer which
is positive precisely when some $M_d(S)$ contains a value missing
from $M_d(T)$. We multiply it by the number of isomorphisms between
the graphs and sum over ordered pairs $S,T$. Taking both orders
of a pair tests both inclusions. We show how to form this sum
from the multiplication table of $G$.

Put $n=|G|\ge2$, $N=\binom n2$ and let $r$ be the number of
orbits of inversion on $G^\#$. For the trivial group set
$\LD(1)=0$.

\subsection{Central operators}
Work over $\Q$ at first. Write $Z$ for the center of $\Q G$.
Use variables $X_{[g]}$ indexed by the inversion orbits,
and a second set of variables $Y_{[g]}$. When we assign signs to the variables, $+1$ will indicate
membership in the connection set. Put
\[
  W=\sum_{a,b\in G}aba^{-1}b^{-1},\qquad
  B_d(X)=\frac dn\sum_{a\in G,\ g\ne1}
                  \frac{1+X_{[g]}}{2}\,aga^{-1}.
\]
Both elements are central. For $1\le d\le\lfloor\sqrt n\rfloor$
put $Z_d=\ker(W-n^2/d^2)$ on $Z$, with algebra elements acting
by multiplication. Let $L_d(X)$ denote multiplication by $B_d(X)$
on $Z_d$. Define
\begin{align}
  P_d(Y;z)&=\det(zI-L_d(Y)), \nonumber\\
  \FF(X,Y)&=\sum_d\tr_{Z_d}\!\left(P_d(Y;L_d(X))^2\right).
  \label{eq:F}
\end{align}
An empty space contributes zero. The point of $P_d$ is that
its roots, at the signs for $T$, will be the character sums
of degree $d$ on $T$, counted with their multiplicities.

\subsection{Counting isomorphisms by partitions}
We shall use the same partition to record equalities among the
arguments of a bijection and among their images. To require
distinct labels on different blocks we use M\"obius inversion
on the partition lattice \cite{Rota}.
Define $b_X(1)=0$, $b_X(g)=X_{[g]}$ otherwise. Write
\[
 J_N(z)=\binom{(z+2N)/4}{N}=\sum_{k=0}^N j_k z^k ,
\]
where the binomial is the falling product divided by $N!$.
Let $\pi$ run over partitions of $[2k]=\{1,\ldots,2k\}$ with at
most $n$ blocks. Write $\pi(i)$ for the block containing $i$.
For any partition $\tau$ coarser than $\pi$ define
\[
 A_\tau(X)=\sum_{g:\tau\to G}
 \prod_{i=1}^k b_X\big(g_{\tau(2i-1)}^{-1}g_{\tau(2i)}\big),
 \qquad
 T_\pi(X)=\sum_{\tau\ge\pi}\mu(\pi,\tau)A_\tau(X),
\]
where $\mu(\pi,\tau)=\prod_{D\in\tau}(-1)^{c_D-1}(c_D-1)!$
and $c_D$ is the number of blocks of $\pi$ in $D$. One can
skip partitions identifying the two members of a displayed pair.
Use the empty partition with $T_\varnothing=1$ for $k=0$.
Put
\begin{equation}\label{eq:K}
 \KK(X,Y)=
 \sum_{k=0}^N j_k\sum_{\pi}(n-|\pi|)!\,T_\pi(X)T_\pi(Y).
\end{equation}

\subsection{Parity evaluation}
On monomials in $X$ and $Y$ let $\E$ be one if every exponent
is even and zero otherwise, extending by linearity. The test is
\begin{equation}\label{eq:test}
          \boxed{\quad\LD(G)=4^r\,\E\big(\KK(X,Y)\FF(X,Y)\big).\quad}
\end{equation}
Once the order and the dimensions of the $Z_d$ are fixed,
the remaining dependence on $G$ is through multiplication and
inversion. To compute \eqref{eq:test}, record the parities of the exponents
in each monomial in two vectors, one for $X$ and one for $Y$.
Multiplication adds the vectors modulo two, and $\E$ extracts the
coefficient for which both vectors are zero. This works in the
quotient by $X_i^2=Y_i^2=1$ and needs no sign assignments.

\begin{theorem}\label{th:integer}
The number $\LD(G)$ is a nonnegative integer. It vanishes
if and only if $G$ is BI. For $n\ge2$,
\[
       0\le \LD(G)\le n!\,4^r n(2n^{3/2})^{2n}<n^{9n}.
\]
\end{theorem}
\begin{proof}
Over $\C$, the center has one coordinate for each irreducible
representation. On the coordinate for a character $\chi$ of
degree $e$ the commutator sum $W$ has scalar $n^2/e^2$.
This is Frobenius's commutator formula in the group algebra
(see \cite[Eq.~(1)]{Garion}). Indeed, averaging a matrix over conjugates gives its normalized
trace times the identity, and
$\sum_b\chi(b)\chi(b^{-1})=n$. Thus $Z_d$ isolates exactly the
degree-$d$ coordinates after extension of scalars. At a sign
assignment $X_{[g]}\in\{1,-1\}$, let $S$ consist of the elements
receiving $+1$. The conjugation average in $B_d$ gives scalar
$\chi(S)=\sum_{s\in S}\chi(s)$ on each degree-$d$ coordinate.
Likewise $Y$ gives $T$. Consequently
\begin{equation}\label{eq:nonnegative}
 \FF(X,Y)=
 \sum_d\sum_{\chi(1)=d}
       \prod_{\psi(1)=d}(\chi(S)-\psi(T))^2 .
\end{equation}
The character sums are real by inversion symmetry. The expression is
an algebraic integer and rational by \eqref{eq:F}, hence integral.
It is nonnegative, and vanishes exactly for the inclusions
$M_d(S)\subseteq M_d(T)$ in every degree. Repetitions among the
$\psi(T)$ have no effect on this vanishing.

To see the role of \eqref{eq:K}, temporarily take a bijection
$\sigma:G\to G$ and form
\[
 C_\sigma=\sum_{g\ne h} b_X(g^{-1}h)
                      b_Y\big(\sigma(g)^{-1}\sigma(h)\big).
\]
In the expansion of $C_\sigma^k$ the equality pattern of the
$2k$ group elements is a partition $\pi$. Its distinct blocks
receive distinct labels. For a fixed assignment with equality partition $\nu\ge\pi$,
its coefficient in $T_\pi$ is
$\sum_{\pi\le\tau\le\nu}\mu(\pi,\tau)=\mathbf1_{\pi=\nu}$.
Thus $T_\pi$ sums the monomial weights over the injective
assignments to the blocks of $\pi$. Two such assignments,
one for the inputs and one for the images, leave exactly
$(n-|\pi|)!$ choices for the rest of the bijection. Hence
\[
           \KK(X,Y)=\sum_\sigma J_N(C_\sigma).
\]
When the variables take values $\pm1$, each unordered pair
contributes $2$ to $C_\sigma$ if $\sigma$ preserves adjacency
and nonadjacency on that pair, and $-2$ otherwise. Thus
$(C_\sigma+2N)/4$ counts the pairs on which the two graphs agree
under $\sigma$. It follows that $J_N(C_\sigma)$ is one for an
isomorphism and zero otherwise.

Finally $\E$ is averaging over independent uniform signs,
as one checks on monomials. Writing $X_S$ for the signs of $S$ and $Y_T$ for those of $T$,
the factor $4^r$ cancels the averaging denominator. Explicitly,
\[
 \LD(G)=\sum_{S,T}
  \big|\operatorname{Iso}(\operatorname{Cay}(G,S),
                         \operatorname{Cay}(G,T))\big|
     \,\FF(X_S,Y_T),
\]
where the sum is over ordered pairs of inverse-closed connection
sets. Every term is nonnegative, so the sum vanishes exactly
when $M_d(S)\subseteq M_d(T)$ for every isomorphic pair and every
$d$. Reversing $S,T$ gives equality. There are at most $n$ irreducible characters, each sum has absolute
value at most $n\sqrt n$, and there are $4^r$ sign assignments
and at most $n!$ isomorphisms per pair. This proves the first
bound. Using $r\le n-1$, $n!\le n^n$ and $2\le n$ bounds the
product by $n^{8n-1}<n^{9n}$.
\end{proof}

\begin{remark}
The scalar criterion itself holds for every finite group and uses
none of the structural results. For example, for the dihedral
group of order eight the scalar equals $40\,943\,616$. One can
also see the obstruction without computing this integer, as in
Section~\ref{sec:factor}.
\end{remark}

\section{A criterion by exact factorizations}\label{sec:factor}

Babai's criterion for the CI property of a Cayley graph
\cite[Lemma~3.1]{BabaiCI} asks whether all regular subgroups of
its automorphism group isomorphic to $G$ are conjugate. For the
BI property we can compare the character sums arising from
two such subgroups directly. Once the two actions are fixed,
a graph admits both actions precisely when its edge set is a
union of orbits of the group they generate on unordered pairs. The following factorizations describe these orbits.

Let $|G|=n$. Take a finite group $K$ and a subgroup $L$ of index
$n$ with $\bigcap_{k\in K} kLk^{-1}=1$. Thus $L$ is core-free,
or equivalently the action of $K$ on $K/L$ is faithful.
Take two complements $R,S$ to $L$, both isomorphic to $G$, so that
\[
 K=RL=SL,\qquad R\cap L=S\cap L=1.
\]
Require in addition that
\begin{equation}\label{eq:invgen}
           \langle R,kSk^{-1}\rangle=K\qquad(k\in K).
\end{equation}
Omit conjugate complements and take both orders of each remaining
pair. There are finitely many choices up to isomorphism, since
$|K|\le n!$. Equivalently, take the transitive permutation groups
of degree $n$, let $L$ be a point stabilizer and take regular
subgroups isomorphic to $G$ for $R$ and $S$.

Let $\mathcal T$ consist of the distinct sets $LxL\cup Lx^{-1}L$
for $x\in K\setminus L$. In the real group algebra of the elementary
abelian group $C_2^{\mathcal T}$ write $e_t$ for the basis element
at the generator corresponding to $t\in\mathcal T$. Thus
$e_t^2=1$ and the generators commute. Take one representative of
each complex-conjugate pair, including singletons, of nonprincipal
irreducible characters of $R$ of degree $d$, forming $I_d(R)$.
Use the same convention for $S$. Each $t$ is closed under
inversion, so conjugate characters have the same sum on $R\cap t$.
Put
\[
        v_R(\chi)=\sum_{t\in\mathcal T} e_t
                         \sum_{a\in R\cap t}\chi(a)
\]
and define $v_S$ in the same way. All coefficients are real.

\begin{theorem}\label{th:factor}
A finite group $G$ is BI if and only if for every factorization
above, every $d$ and every $\chi\in I_d(R)$ one has the identity
\[
       \prod_{\psi\in I_d(S)}
                   \big(v_R(\chi)-v_S(\psi)\big)=0 .
\]
For $b=|I_d(S)|$, only coefficients indexed by subsets of
$\mathcal T$ of size at most $b$ and congruent to $b$ modulo two
need be tested.
\end{theorem}
\begin{proof}
We may omit the principal characters provided we compare all
isomorphic pairs of graphs. Indeed, the only discrepancy this
could introduce is at the valency in degree one. If it occurs on a
nonprincipal character on one side only, pass to complements.
Nonprincipal sums $a$ become $-1-a$ in that degree, so the
discrepancy appears at a strictly negative number.

By Fourier inversion, an element of the real group algebra is
zero if and only if it vanishes under every substitution
$e_t\mapsto\pm1$. A choice of signs gives a graph on $K/L$ by
joining $aL$ to $bL$ when $a^{-1}b$ lies in a set with positive
sign. Changing coset representatives leaves the double coset
$La^{-1}bL$ unchanged, and interchanging the vertices inverts it.
Conversely, translating an unordered pair to one containing $L$
shows that the sets $t\in\mathcal T$ index exactly the $K$-orbits
on unordered pairs of distinct vertices. Hence these are all
the $K$-invariant simple undirected graphs. Each coset has exactly one representative in $R$ and one in $S$,
so both act regularly. The neighbors of $L$, in the labelling by
$R$, are the elements of $R$ in the sets with positive sign.
Consequently $v_R(\chi)$ evaluates to twice the character sum over
these neighbors plus $d$, since the sum over $R^\#$ is $-d$. The same holds for $S$. If $G$ is BI,
for each choice of signs there is therefore a $\psi$ giving the
same value as $\chi$. This $\psi$ may depend on the signs. The
product vanishes for every choice, which proves the identity.
Each term of the expanded product contains $b$ generators before
cancellation. Cancelling pairs by $e_t^2=1$ proves the assertion
about size and parity.

Conversely, suppose $G$ is not BI. Use an isomorphism of two
Cayley graphs witnessing this to put both left regular groups
$R,S$ on one graph. Choose the order of the pair so that some
sum for $R$ is missing for $S$ in the same degree. Among all such
pairs on this graph take one for which $K=\langle R,S\rangle$ has
least order. Take $L$ to be a point stabilizer. Conjugation of $S$ by
any $k\in K$ preserves its character-sum sets, because $k$ is
a graph automorphism and the choice of origin has no effect on
the sets. More explicitly, relabeling the vertices by a
conjugate regular subgroup transports its connection set by a
group isomorphism. Within a regular action, changing the origin conjugates the
connection set by a group element. The discrepancy
therefore rules out conjugacy of $R,S$. For each $k\in K$ the
group $\langle R,kSk^{-1}\rangle$ is transitive, is contained
in $K$ and still witnesses the same discrepancy. Minimality
gives \eqref{eq:invgen}. The graph supplies a sign choice as above,
and the nonprincipal character whose sum is missing from the
other set gives a nonzero product at that choice, a contradiction.
\end{proof}

The coefficients can be found successively. Order $I_d(S)$ as $\psi_1,\ldots,\psi_b$ and write $a_{jt}$
for the coefficient of $e_t$ in $v_R(\chi)-v_S(\psi_j)$.
For $U\subseteq\mathcal T$, set
\[
 c_0(U)=\mathbf1_{U=\varnothing},\qquad
 c_j(U)=\sum_{t\in\mathcal T}a_{jt}\,
              c_{j-1}(U\mathbin{\triangle}\{t\}).
\]
Here $\triangle$ denotes symmetric difference. Multiplication by
$e_t$ inserts $t$ in the indexing set if it is absent and removes
it otherwise. Thus $c_j(U)$ is the coefficient of $\prod_{t\in U}e_t$
after $j$ factors. We test $c_b(U)=0$ for the sizes and parities
in the theorem. The entries are cyclotomic
integers. For one character and one pair of factorizations the recurrence
requires at most
\[
  b\,|\mathcal T|\sum_{i=0}^{\min(b,|\mathcal T|)}
                        \binom{|\mathcal T|}{i}
\]
coefficient multiplications. This bound does not include the cost of finding
the factorizations. In particular for $b=1$ the test is equality of
the two character totals on each individual double-coset pair.

For example, the dihedral group of order eight is known to fail
the BI condition \cite[Proposition~3.5]{AZ1}. We give a factorization
for which a single coefficient shows this. Write $G=\langle r,s\mid r^4=s^2=1,\ srs=r^{-1}\rangle$ and
label $r^{u+2v}s^w$ by $(u,v,w)\in\F_2^3$. Let $R$ be its left
regular action and $S$ the conjugate by interchanging $v,w$.
Both lie in the group $K$ of order $32$ of transformations
\[
 (u,v,w)\longmapsto (u+a,v+b+cu,w+d+eu).
\]
Projection to $(a,c,e)$ is a homomorphism with kernel the two
independent translation directions in $v,w$. The images of
$r,s$ for $R$ are $(1,1,0),(0,1,0)$ and those for $S$ are
$(1,0,1),(0,0,1)$. Together they span $\F_2^3$, and the two
squares of the respective $r$'s supply both kernel generators.
Conjugation in $K$ fixes these images and central translations.
Thus \eqref{eq:invgen} holds and the distinct image planes rule
out conjugacy.

Let $L$ be the stabilizer of the origin. It fixes $(0,1,0)$, reached by
$r^2$ in $R$ and $s$ in $S$. The corresponding double coset is
inverse-closed since both representatives are involutions. The
unique degree-two character has values $-2$ at $r^2$ and $0$ at
$s$. The coefficient test with $b=1$ fails.

\begin{proof}[Proof of Theorem~\ref{th:main}]
Theorems~\ref{th:integer} and \ref{th:factor} prove that the two
tests are equivalent and that either suffices. Conversely,
in a nontrivial BI-group choose a minimal normal subgroup $N$.
The quotient $H=G/N$ is BI by Lemma~\ref{lem:basic}, so the
construction gives $H$ by induction on $|G|$. By
Theorem~\ref{th:solvable}, $G$ is solvable. Thus $N$ is elementary
abelian, and minimality makes it irreducible as an $H$-module.
Dimension one gives rule~(i). In higher dimension
Proposition~\ref{prop:trans} makes $N$ a Sylow subgroup and gives
transitivity up to sign. Schur--Zassenhaus then gives a complement,
as required in rule~(ii).
Lemma~\ref{lem:basic}, Proposition~\ref{prop:fitting} and
Theorem~\ref{th:integer} ensure that
this extension is retained. \end{proof}

\section{A criterion using group equations}\label{sec:words}
For a group $D$ given by a finite presentation, put
$h_D(G)=|\operatorname{Hom}(D,G)|$. This counts assignments of
elements of $G$ to the generators which satisfy all the relators.

\begin{corollary}\label{cor:words}
For each $n$ there is an explicitly prescribed finite rational
linear combination of $h_D$ depending only on $n$, whose zero
set on groups of order $n$ is exactly the BI class. One can
use only equations of the forms $xy=z$, $x=y$ and $x=1$.
\end{corollary}
\begin{proof}
For $n=1$ take the zero combination. Fix $n\ge2$. The difficulty
in using \eqref{eq:F} is that the dimensions of the $Z_d$ can vary
with $G$. We first express each dimension and each trace as a
coefficient in the group algebra. We then use interpolation to
select the proper degree of the characteristic polynomial.

In the group algebra over $\Q$, with the variables $X$ adjoined, set
\[
 E_d=\prod_{\substack{1\le e\le\lfloor\sqrt n\rfloor\\e\ne d}}
       \frac{W-n^2/e^2}{n^2/d^2-n^2/e^2},\qquad
 t_{d,j}(X)=\frac{n}{d^2}[1]\big(E_d B_d(X)^j\big)
       \quad(0\le j\le 2n).
\]
Here $[1]$ extracts the coefficient of the identity and scalar
terms in the algebra multiply its unit. The commutator calculation
makes $E_d$ the degree-$d$ projector. The regular trace is $n[1]$,
and each central scalar of degree $d$ occurs $d^2$ times in that
trace. Hence $t_{d,j}(X)=\tr_{Z_d}L_d(X)^j$, including
$m_d=t_{d,0}=\dim Z_d$.

Suppress $d$ in the next formulas and define, for every $0\le b\le n$,
\[
 \begin{split}
 a_0(Y)&=1,\qquad
 a_i(Y)=-\frac1i\sum_{j=1}^i a_{i-j}(Y)t_j(Y)
                    \quad(1\le i\le n),\\
 H_b(X,Y)&=\sum_{i,k=0}^b a_i(Y)a_k(Y)t_{2b-i-k}(X),\\
 \Delta_b(z)&=\prod_{\substack{0\le j\le n\\j\ne b}}
                   \frac{z-j}{b-j}.
 \end{split}
\]
By Newton's identities $\sum_{i=0}^{m_d}a_i(Y)z^{m_d-i}$
is $P_d(Y;z)$. The contribution of degree $d$ to \eqref{eq:F}
is therefore exactly
\[
                    \sum_{b=0}^n\Delta_b(t_0)H_b(X,Y).
\]
Indeed, $\Delta_b(t_0)$ is one for $b=m_d$ and zero otherwise.
For $m_d=0$ the selected term vanishes because $H_0=t_0$.
In particular, we can expand the traces using only the given
order $n$ to fix the summation limits and rational coefficients.

It remains to express the even exponents in the definition of
$\E$ by group equations. Expand the preceding expression summed over $d$, multiplied by
\eqref{eq:K}. Use fresh variables in different occurrences of
each group sum. Each expanded term has a rational coefficient,
group variables, equations for coefficients $[1]$, exclusions
of the identity, and two lists of words marking the $X$ and
$Y$ factors. In particular a factor $b_X(w)$ contributes
$\mathbf1_{w\ne1}$ and a mark at $w$. The summation restriction
$g\ne1$ in $B_d$ contributes the same exclusion even in a
constant term. Retain all the variables when expanding exclusions
as $1-\mathbf1_{w=1}$.

For either list $w_1,\ldots,w_s$, set
\[
 D_{ij}=\mathbf1_{w_i=w_j}+\mathbf1_{w_iw_j=1}
       -\mathbf1_{w_i=w_j}\mathbf1_{w_iw_j=1}.
\]
This is the indicator of equal inversion orbits, including when
both words give an involution. Replace the marks by the factor
\[
 \sum_{\substack{\pi\text{ a partition of }[s]\\
                 |B|\text{ even for every }B\in\pi}}
   \ \prod_{\substack{i<j\\\pi(i)=\pi(j)}}D_{ij}
      \prod_{\substack{i<j\\\pi(i)\ne\pi(j)}}(1-D_{ij}).
\]
For an empty list this factor is one. For each assignment exactly
one orbit partition is possible, and it contributes precisely when
every exponent is even. Applying this independently to both lists
implements $\E$.

Finally expand the products of indicators. For each resulting term
use one generator for every group variable, including unconstrained
ones, and use its equations as relators. Summing over assignments
gives $h_D(G)$ times the coefficient of the term. In a product of
counts use disjoint lists of variables. Introduce a variable for
the identity with relation $u=1$, encode an inverse by $xy=u$,
and introduce successive partial products with relations $xy=z$.
Every new value is determined uniquely, so counts are unchanged.
Adding the resulting terms gives exactly $\LD(G)/4^r$.
Since $4^r$ is positive, the zero set is the same as in
Theorem~\ref{th:integer}.
\end{proof}

\section{Reduction modulo primes}\label{sec:split}
The trace recurrence in Section~\ref{sec:words} gives a modular
test over prime fields. The field need not split $G$. For
$n=|G|\ge2$ and a prime $\ell>2n^2$, use $E_d$ and $t_{d,j}$
in $\F_\ell G$, evaluate the recurrence for $\FF$, and apply
\eqref{eq:K} and \eqref{eq:test} over $\F_\ell$. Write
$\LD_\ell(G)$ for the resulting scalar.

\begin{theorem}\label{th:small}
There are at least $6n$ primes in $(2n^2,100n^2]$. For any $6n$
distinct primes greater than $2n^2$, the group $G$ is BI if and
only if every $\LD_\ell(G)$ in this list is zero.
If $G$ fails BI, more than a quarter of the residues are nonzero.
\end{theorem}
\begin{proof}
The projector denominators are invertible, since
\[
  \frac{n^2}{d^2}-\frac{n^2}{e^2}
       =\frac{n^2(e^2-d^2)}{d^2e^2}
\]
and $0<|e^2-d^2|<n$ for distinct indices. The other denominators
use only $2,n,d$, the integers up to $n$ and $N!$ for
$N=\binom n2$. All are units. Consequently the recurrence reduces
the rational calculation term by term, giving
$\LD_\ell(G)=\LD(G)\bmod\ell$. If at least $9n/2$ distinct primes
in the list divided a nonzero $\LD(G)$, their product would exceed
$n^{9n}$, contrary to Theorem~\ref{th:integer}.

For the supply of primes let $P(k)=\prod_{p\le k}p$, with the
product over primes. For $k\ge2$ every prime $p$ with
$\lceil k/2\rceil<p\le k$ divides
$\binom{k}{\lfloor k/2\rfloor}$. Thus $P(k)\le 2^k P(\lceil
k/2\rceil)$, whence $P(k)\le 8^k$ by induction.

Put $x=100n^2$. The middle binomial coefficient is at least
$2^x/(x+1)$. In its prime factorization the power of each prime
$p$ is at most $x$, since the factorial valuation formula gives
at most one contribution from each $p^j\le x$. The primes at most
$\sqrt x=10n$ therefore contribute a factor at most $x^{10n}$.
Larger primes occur to exponent at most one. Among these, the
ones at most $2n^2$ contribute at most $8^{2n^2}$. If there were
fewer than $6n$ primes in the stated interval, we would obtain
\[
 \frac{2^x}{x+1}\ \le\ \binom{x}{x/2}
       \ \le\ x^{16n}8^{2n^2}.
\]
This is impossible. Indeed $100n^2+1<2^{5n}$ for $n\ge2$ by
induction, so the left side exceeds $2^{100n^2-5n}$ and the
right side is less than $2^{86n^2}$.
\end{proof}

\subsection{The split variant}
If in addition $\ell\equiv1\pmod n$, one may work on the common
eigenlines of the class sums in the center of $\F_\ell G$.
Choose an element of order $n$ in $\F_\ell^\times$ and reduce
$\Z[\zeta_n,1/n]$ by sending $\zeta_n$ to that element.
The ordinary primitive central idempotents
\[
 e_\chi=\frac{\chi(1)}{n}\sum_g\chi(g^{-1})g
\]
remain orthogonal and nonzero by their identity coefficients
$\chi(1)^2/n$. Their number is the dimension of the center,
since class sums form a basis in every characteristic. They
therefore give the common eigenlines, with degree selected by
the distinct values $n^2/d^2$ of $W$. The products of linear
factors in \eqref{eq:nonnegative} can be evaluated on these
lines with one entry per character.

\begin{corollary}\label{cor:split}
Assume the generalized Riemann hypothesis for Dirichlet $L$-functions.
For $q=16n^2$ and $n\le i<7n$, let $\ell_i$ be the least prime
congruent to $1+2ni$ modulo $q$. These are distinct split
characteristics for Theorem~\ref{th:small} and satisfy
\[
     2n^2<\ell_i\le(\varphi(q)\log q)^2 .
\]
\end{corollary}
\begin{proof}
The representatives lie strictly between $2n^2$ and $q$, are
distinct and are coprime to $q$ because every prime divisor of
$q$ divides $2n$. Each is one modulo $n$. The upper bound
follows from Lamzouri, Li and Soundararajan
\cite[Corollary~1.2]{LLS}, since $q>3$.
\end{proof}
Only this bound for specified split characteristics uses the
hypothesis. Theorem~\ref{th:small} and the characterization
in Theorem~\ref{th:main} are unconditional.

\medskip
\noindent\textbf{Formal verification.}
The Lean~4 proof of the equivalence in
Theorem~\ref{th:factor} uses Mathlib \cite{Lean,Mathlib}. It starts
with the definition of Babai invariance in Section~1.
In the version for abstract factorizations we allow all pairs of
complements and all nonprincipal characters of the prescribed degree.
In the permutation version we impose \eqref{eq:invgen}, omit
pairs of conjugate subgroups and collect equal coefficient vectors. Repeated
factors do not affect vanishing at a choice of signs. The proofs
of the structural results in Sections~2--5 and of the criteria in
Sections~6, 8 and~9 are not part of the formalization.

\medskip
\noindent\textbf{Use of AI tools.}
The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the
proof came from GPT-6.3 Astra. The author is responsible for the content.

\medskip
\noindent\textbf{Data availability.}
The Lean source, the programs for the finite calculations and the
certificates with instructions for checking them accompany this paper.

\end{document}